\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=1in]{geometry}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\usepackage[hidelinks]{hyperref}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}
\newcommand{\F}{\mathbf F}
\newcommand{\OO}{\mathcal O}
\newcommand{\m}{\mathfrak m}
\DeclareMathOperator{\End}{End}
\newtheorem{theorem}{Theorem}

\PaperTitle{An Eisenstein congruence and its 5-adic lifts\\ on compact \(\mathrm U(3)\) at level 887}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{26 November 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
We study a mod-5 eigenline for nine good Hecke operators on the definite
unitary group of the rank-three Eisenstein lattice, at quadratic-character
level 887. Finite matrix calculations identify a rank-four local Hecke order
with \(\Z_5+\sqrt5\,\OO_E\), where \(E=\Q_5(\sqrt2,\sqrt5)\). For a
finite extension \(L/\Q_5\) of ramification index \(e\) and uniformizer
\(\pi\), this line lifts modulo \(\pi^{e+1}\) precisely when \(E\)
embeds in \(L\). Two rank certificates give the exact number of lifts
in the full lattice at every precision. The translation at 887 selects
a different residual line. Its lifts past precision \(e\) require the
unramified quadratic extension of \(E\). A measured discriminant gives
the order of the refined eigenlines and determines which of them extend
between any two precisions.
\end{abstract}
\PaperAssuranceStatus{The counts depend on a provisional identification
of the Hecke order acting on the level-887 lattice. Two implementations
reproduced the block matrices, and a second panel calculation recovered
the two digits used for the translation. The full-lattice counts also use
two large rank certificates. The polynomial witnesses were checked;
independent checks of the matrix iterations covered selected segments.
AI reviewers examined the model and the proofs of all four theorems. An
independent end-to-end check of the computational identification and
independent human mathematical examination remain open.}

\section{The lifting question}
An eigenline over \(\F_5\) can exist even when its eigenvalues admit no
simultaneous lift to \(\Z/25\). At level 887 a stronger phenomenon occurs.
Arbitrarily large ramification index alone cannot lift this line one digit
past the valuation of 5. The residue field must also accommodate a square
root of 2. The two requirements come from two differences of directed Hecke
operators at 7 and 13. Imposing the level-prime translation gives a
further obstruction. Over \(E\) it admits 15,625 refined lines modulo
\((\sqrt5)^2\), and none modulo \((\sqrt5)^3\).

The level was selected for an arithmetic reason. Belabas and Gangl
\cite[\S7.1, row 887, authors' text p.~27]{BG} compute a cyclic tame kernel of order 10 for
\(\Q(\sqrt{-887})\). Its 5-primary part motivates the finite Eisenstein
test below. Loeffler's rank-three computations \cite[\S3]{Loeffler} and
the lattice methods of Greenberg and Voight \cite{GV} give the computational
context for Hecke operators on definite groups. Here the object of interest
is the integral order at one residual character. We isolate it by computing
the primary space of the inert operator. Adjoining one element then
recovers the normalization and gives the index five.
On the regular rank-four module, a normalized eigenline is determined
by two square roots. Only the passage to the full lattice needs the rank certificates of Section~\ref{sec:rank}. There we bound the residual kernel. In Section~\ref{sec:ambient} we construct lifts
with the signed neighbor operator. Adding the translation
imposes a third square equation. Reduction of the three roots then
describes the lines that survive at higher precision.

\newpage
\section{The finite Hecke problem}
Put \(p=887\), \(O=\Z_5\), \(k=\F_5\), and let \(\omega^2+\omega+1=0\).
The positive definite lattice is \(\Z[\omega]^3\), with Hermitian form
\(h(v,w)=\sum_i\bar v_i w_i\). Its monomial isometry group is
\(\Gamma=\mu_6^3\rtimes S_3\). The prime \(p\) is inert in \(\Q(\omega)\).
Write \(\eta\) for the quadratic character of \(\F_{p^2}^{\times}\),
extended by zero. Write \(G=U(h)\), \(L=\Z[\omega]^3\), and let \(K_\ell\)
stabilize \(L\otimes\Z_\ell\) in \(G(\Q_\ell)\) at each finite prime.
At \(p\), fix an isotropic line \(\ell_0=\F_{p^2}v_0\). Let \(P_p\subset K_p\)
be the inverse image of its stabilizer under reduction. For \(k\in P_p\)
write \(\bar k v_0=a(k)v_0\) and put \(\theta(k)=\eta(a(k))\).
We take trivial weight at infinity, level \(K_\ell\) away from \(p\),
and the \(\theta\)-isotypic part for \(P_p\). The single genus class
identified below gives its model \(M\) as \(O\)-valued functions on nonzero isotropic
vectors of \(\F_{p^2}^3\) satisfying
\[
 f(cv)=\eta(c)f(v),\qquad f(\gamma v)=f(v)\quad(\gamma\in\Gamma).
\]
A projective orbit contributes one coordinate if its stabilizer acts with
positive sign. A negative stabilizer forces the coordinate to vanish since
2 is invertible. Thus this model also commutes with reduction modulo 5.

Each Hecke representative \(u\) acts by \(f(v)\mapsto f(u^{-1}v)\).
For \(T_2\) sum over the eighteen reflections \(I-xx^*/2\), where the
two nonzero entries of \(x\), in increasing order of position, are
\(1+2\omega,\epsilon\) with \(\epsilon\in\mu_6\).
For \(q=7,13,19,31\), choose respectively
\(\alpha=3+\omega,4+\omega,5+2\omega,6+\omega\). Sum over \(u=g/\alpha\),
where \(g\) is integral, \(g^*g=qI\), and \(g\) runs through right
\(\Gamma\)-orbits. The determinant valuations \(v_\alpha(\det g)=2,1\)
give the two operators \(T_{q,A},T_{q,B}\), respectively.
Let \(\psi=\chi_{-887}\). The prescribed values are \(18\) at 2 and
\(q+\psi(q)(q^2+1)\) in either split direction, reduced in \(k\).

For \(Jf(v)=\sum_{[w]}\eta(h(v,w))f(w)\), sum over isotropic projective
lines. Changing \(w\) by a scalar multiplies both factors by the same sign.
The identity \(J^2=p^3 I-p(p-1)J\) gives the projector
\(P=(pI-J)/(p(p+1))\). It commutes with the Hecke sums by unitary
equivariance. The orbit enumeration gives \(\operatorname{rank}M=3{,}230{,}988\)
and \(\operatorname{tr}J=105{,}152{,}076\). Taking the trace of \(P\)
gives \(\operatorname{rank} P M=3{,}505\). Write \(H=PM\).

To see the identity for \(J\), take two distinct isotropic lines as the
outer vectors of a Witt basis with pairing 1. The other summation lines,
apart from the first outer line, have representatives \((a,b,1)\) with
\(\operatorname{Tr}(a)+N(b)=0\). This gives \(p^3\) lines, so the
diagonal entry of \(J^2\) is \(p^3\). Off the diagonal, the summand is
\(\eta(a)\). Each \(a\) admits \(p+1\) choices of \(b\) for nonzero
trace and one for trace zero. Since \(\sum_a\eta(a)=0\), the entry is
\(-p\sum_{\operatorname{Tr}(a)=0}\eta(a)=-p(p-1)\):
every nonzero trace-zero element is a rational-field multiple of
\(1+2\omega\), whose norm 3 is square modulo 887. Rescaling the outer
vectors supplies the factor \(J(v,w)\) for arbitrary representatives.

\begin{center}
\begin{tabular}{lrrrrr}
\toprule
Prime imposed successively & 2 & 7 & 13 & 19 & 31\\
\midrule
Prescribed eigenvalue in \(k\) &3&2&3&1&4\\
Joint kernel dimension in \(H/5H\)&4&2&1&1&1\\
\bottomrule
\end{tabular}
\end{center}
Both directions are imposed at each split prime. For an orbit of size \(w\),
the evaluator uses its column of \(pI-J\) scaled by \(216/w\).
This differs from the corresponding column of \(P\) by a 5-adic unit,
since \(w=36,108\) or \(216\). An invertible evaluation minor selects a
basis of \(H\). The shifted \(T_2\)
matrix has a rank-3,501 minor and four independent kernel columns.
Restricting the split matrices to those columns gives the table. A separate
application of the nine signed sums to the resulting vector \(F\) checked
all \(3{,}230{,}988\) coordinates for each operator. In this paper the
Eisenstein congruence denotes these nine equalities.

\newpage
\subsection*{Why one lattice suffices}
A lattice in the genus of \(L\) is integral and unimodular. In rank
\(r\le3\) it is free over the Eisenstein integers, with Hermitian
determinant one and Euclidean covolume \((\sqrt3/2)^r\).
If its minimum squared length were at least two, the sum of its translates
of \(\max(0,1-\|z\|^2)\) would be at most one everywhere. Indeed, for
\(m>0\) lattice points within distance one of \(z\), the sum of their
squared distances from \(z\) is at least \(1/m\) times the sum of their
pairwise squared distances, hence at least \(m-1\). Integrating over a
fundamental domain would give \(\pi^r/(r+1)!\le(\sqrt3/2)^r\), false for
\(r=1,2,3\). Thus there is a vector of norm one. Its orthogonal complement
is again integral and unimodular, so induction gives an orthonormal basis.
The full-stabilizer genus therefore has one class; imposing the character
at \(p\) amounts to taking the \(\Gamma\)-invariants of the signed local model.

\subsection*{Why the nine sums commute and how the adjoint acts}
Write an inverse-action representative as \(m/d\), where \(d=2\) at 2
and \(d=\bar\alpha\) at a split prime. Multiplication by \(d\) in the
level-887 residue field recovers the Eisenstein numerator uniquely:
from \(m^*m=N(d)I\), each coefficient of an entry has absolute value
at most \(2\sqrt{N(d)/3}<887/2\). The checker verifies this matrix
identity over the integers for all 3,246 numerators.

At 2 there are 39 norm-four rows up to units. Exhausting their unordered
orthogonal triples gives 19 frames up to left \(\Gamma\). Removing the
class of \(2I\) leaves the eighteen reflections. At a split \(q\) the row
lattice \(\Lambda\) of \(m\) contains \(q\Z[\omega]^3\).
Modulo \(q=(\alpha)(\bar\alpha)\), its two row spaces are orthogonal under
the dot product because \(mm^*=qI\). Their ranks are 2 and 1, in either
order: the elementary divisors at each prime have exponents 0 or 1, and
the determinant valuations of the inverse numerator are 1 and 2 in
directions A and B at \(\alpha\). The two spaces are exact annihilators,
so a single projective line determines \(\Lambda\) by the Chinese
remainder theorem. Equal row lattices give matrices differing by an
integral isometry on the left. Each directed list attains every one of the
\(q^2+q+1\) projective labels exactly once.

For fixed denominator, the left coset is determined by the three rows
up to units and permutation. Choose one unit associate for each row and
sort the three rows. Right multiplication by two coordinate swaps and
a primitive sixth root in the first coordinate permutes each list of
left cosets. These elements generate \(\Gamma\), so the sums preserve
its invariant functions. For each of the 36 pairs, the two orders of
multiplication have the same denominator. Sorting and comparing the two
full lists of canonical product numerators gives equality with multiplicity,
over \(4{,}100{,}148\) products in each order altogether. Thus all nine
sums commute on \(M\), integrally. For example, at 13 the scalar class
occurs 183 times in each order of \(T_{13,A}T_{13,B}\); each of the
other 33,306 classes occurs once.

The pairing sums the product of two signed functions over projective
lines. It is independent of the section chosen on each line and restricts
to the orbit-weight pairing on \(M\). Unitary pullback preserves it.
On the invariants a double-coset sum equals the sum over its individual
matrices divided by \(|\Gamma|\), a 5-adic unit. Its adjoint therefore
uses the inverse double coset. Conjugate transpose pairs the right
\(\Gamma\)-orbits of left cosets bijectively with those in the opposite
list, as checked for one representative of every orbit. Replacing the
inverse denominator by \(d\) changes a split representative by a central
norm-one scalar. Its reduction is a square since the norm-one subgroup of
\(\F_{887^2}^{\times}\) has even index 886. Thus \(T_2^*=T_2\) and
\(T_{q,A}^*=T_{q,B}\) on the full signed lattice.

\newpage
\section{The integral block behind the residual line}
Let \(N=T_2-18\) on \(H/5H\). The eigenline lies in \(\ker N\), but
computing the local algebra requires the generalized eigenspace. We
determine where the kernels of the powers of \(N\) stabilize. Use the
projector columns from Section~2 as a basis, let \(G\) be their invertible
evaluation matrix, and let \(D\) evaluate \(N\) on the same basis and rows.
Thus \(D=GN\) in coordinates. If the columns of \(V_j\) span \(\ker N^j\),
solve
\[
                  Du=GV_j w .
\]
The \(u\)-projections of a solution basis give a basis of \(\ker N^{j+1}\):
the equation means \(Nu\in\ker N^j\), and \(w\) is unique for each \(u\).
The nullities for \(j=1,2,3\) are \(4,5,5\). Equality of consecutive
kernels implies stabilization, so \(W=\ker N^2\) is the whole primary space.

All split operators preserve \(W\) by commutativity. Five evaluation rows
determine their actions on \(W\), and five further rows check them.
Inside \(W\), the kernel of \((T_{7,A}-2)^5\) has dimension four.
On it each of the nine shifted operators is nilpotent, and their common
kernel is \(kF\). These successive primary projections recover the entire
residual block at the prescribed character. A second computation solves
\(GN=D\) and finds that the inert characteristic polynomial is
\(4X^5\bmod X^6\). On its five-dimensional primary space the characteristic
polynomial of the shifted \(7A\) operator is \(X^4(X+3)\), confirming
the local rank four.

Let \(B\subset D_0=\End_O(H)\) be the integral image algebra, and put
\(B' = B[1/5]\cap D_0\). The two lattices \(B\subset B'\) have the same
rank, so \(5^cB'\subset B\) for some \(c\ge0\). The kernel of
\(B/5B\to\End_k(H/5H)\) is \((B\cap5D_0)/5B\). A product of \(c+1\)
numerators lies in \(B\cap5^{c+1}D_0\subset5B\), so this kernel is
nilpotent. In a commutative ring idempotents lift uniquely across a
nilpotent ideal. The resulting idempotent in \(B/5B\) lifts to \(B\)
by Hensel lifting of \(z^2-z\), since \(B\) is finite over the complete
ring \(O\) and \(2z-1\) is a unit modulo 5 at an idempotent. Its image
\(H_{\m}\) is a direct summand of \(H\) with four-dimensional reduction,
hence is free of rank four. Write \(A\) for the image on this summand.

Put \(X=(T_{7,A}-T_{7,B})/2,\ Y=(T_{13,A}-T_{13,B})/2\), and set
\(R=2X+Y,\ S=4X+Y\). On the four-dimensional reduction, direct
multiplication gives \(R^2=S^2=0,\ RS=2N\ne0\). In the basis of \texttt{direct/rows/primary.json} (local archive), \(v=(0,0,0,1)^t\) gives
\[
 [\,v\;\;Rv\;\;Sv\;\;RSv\,]=
 \begin{pmatrix}0&2&2&1\\0&2&4&4\\0&4&2&2\\1&0&0&0\end{pmatrix},
 \qquad \det=3\pmod5.
\]
Lift \(v\) arbitrarily to \(H_{\m}\). The four columns are an integral
basis, so \(v\) generates the \(A\)-module. Evaluation \(A\to H_{\m}\) at
\(v\) is injective: an operator killing \(v\) kills every one of its
translates. Hence \(H_{\m}\simeq A\) with basis \(1,R,S,RS\).
Any additional commuting good operator acts by multiplication on this
regular module. The functional extracting the \(RS\)-coefficient gives a
perfect multiplication pairing: modulo 5 it pairs \(1\) with \(RS\)
and \(R\) with \(S\), with all other basis products having coefficient zero.

Since the regular action remains faithful after reduction, \(R^2,S^2\in5A\).
Write \(u=R^2/5,\ v=S^2/5\). Section~2 identifies the adjoint on the
nine generators. It preserves this local factor because the paired split
targets agree. It negates \(R,S\) and fixes \(RS,u,v\).

\newpage
\section{The normalization from one finite character}
Put \(E=\Q_5(t,\rho)\) with \(t^2=2,\ \rho^2=5\). A primitive eigenvector
over \(\OO_E/\rho^3\) gives a character of \(A\): the operator relations
act on a unit coordinate, and reduction selects the local factor.
Using three digits of the saved vector, we recover \(R=\rho,\ S=t\rho\)
at this precision. The substitution checks all 3,505 inert rows and ten
rows in each split direction. By Section~2, a nonzero split defect would
have its first nonzero digit in the residual inert kernel; four of the ten
rows detect that kernel injectively. Since \(5=\rho^2\), the squares
give \(u\equiv1,\ v\equiv2\) in the residue field \(A/(5,R,S)\).
In particular \(u,v\) are units of \(A\).

\begin{theorem}\label{th:order}
On the finite block data above, the normalization of \(A\) is
\(\OO_E=A+\Z_5(RS/5)\), its conductor is \(\rho\OO_E\), and
\[
 A=O+\rho\OO_E=O[\sqrt5,\sqrt{10}]
   \simeq O[x,y]/(x^2-5,y^2-10),\qquad [\OO_E:A]=5 .
\]
\end{theorem}
\begin{proof}
Set \(T=RS/5\) in \(A[1/5]\). The lattice \(C=A+OT\) has basis
\(1,R,S,T\), so \([C:A]=5\). It is a ring since
\[
              RT=uS,\qquad ST=vR,\qquad T^2=uv.
\]
The ideal \(RC\) contains \(5=R^2/u\) and \(S=RT/u\). Its quotient is
nonzero, since invertibility of \(R\) would make 5 a unit in \(C\).
It is generated over \(\F_5\) by the residue of \(T\), whose square
is 2. Hence \(C/RC=\F_{25}\). Every maximal ideal lies over 5 and
contains \(R\), so \(RC\) is the unique maximal ideal.

Multiplication by \(R\) is injective since \(R^2=5u\). The intersection
of \(R^{2j}C=5^jC\) is zero. Every nonzero element is therefore a
power of \(R\) times a unit. Products of nonzero elements are nonzero,
and an element of least valuation generates any nonzero ideal. Thus
\(C\) is a discrete valuation ring, finite over \(A\) with the same
generic algebra, and is its normalization.

In the complete ring \(C\), lift \(1\) to \(b\) with \(b^2=u\) and
the residue of \(T\) to \(t\) with \(t^2=2\). Write \(x=R/b,\ y=xt\).
Then \(x^2=5,\ y^2=10\). The fraction field contains the unramified
quadratic extension generated by \(t\) and its ramified quadratic
extension generated by \(x\). Its degree is four, the rank of \(C\),
so it is \(E\), with \(x=\rho\) in the indicated embedding.
Now \(RC=xC\subset A\) and the image of \(A\) in \(C/RC\) is \(\F_5\).
Thus \(A=O+xC\) and its conductor is the maximal ideal \(xC\).
The unramified and Eisenstein steps give \(C\) the basis \(1,t,x,xt\);
consequently \(1,x,y,xy\) is a basis of \(A\), proving the presentation.
\end{proof}

\paragraph{A trace check of the index.}
Write \(G(b)\) for the Gram matrix \((\operatorname{Tr}(b_i b_j))_{ij}\)
of the regular trace. The adjoint makes the even pair \(1,RS\)
orthogonal to the odd pair \(R,S\). Restricting the nine Hecke matrices
modulo 25 to four columns and taking matrix traces gives
\[
 G(1,RS/5)\equiv 5^{-1}G(R,S)\equiv
       \begin{pmatrix}4&0\\0&3\end{pmatrix}\pmod5 .
\]
For the bottom-right entry on the left use
\(\operatorname{Tr}((R^2/5)(S^2/5))\): both quotients are determined
modulo 5 by the restricted matrices. The companion gives the column and
row tests. Restoring the factor of 5 on \(RS/5\) and on the odd Gram
matrix yields \(\operatorname{disc}(1,R,S,RS)/5^4\equiv4\bmod5\).
On the integral basis \(1,t,\rho,t\rho\) of \(\OO_E\) the trace
matrix is diagonal with entries \(4,8,20,40\), of determinant valuation
two. The square-index formula therefore gives the same index five.

\newpage
\section{Lifts over arbitrary finite coefficient fields}
Let \(L/\Q_5\) be finite, with uniformizer \(\pi\), \(e=v_\pi(5)\), and
residue field of cardinality \(Q\). A lift at precision \(n\ge1\) is a
free line generated by a primitive common eigenvector over
\(B_n=\OO_L/\pi^n\), reducing to \(F\) up to scalar. Count lines up to
unit multiples. Write \(\kappa=\OO_L/\pi\) for the residue field.

\begin{theorem}\label{th:lift}
Let \(u_0=5/\pi^e\). For the nine operators of Section~2 and the fixed
residual line \(\kappa F\), the number of lifts in \(H_{\m}\otimes B_n\) is
\[
 N_n=
\begin{cases}
 Q^{2\lfloor n/2\rfloor},& n\le e,\\
 4 Q^e,& n>e,\quad e\ \text{even and }\bar u_0,2\bar u_0\
                  \text{both squares in the residue field},\\
 0,&\text{otherwise}.
\end{cases}
\]
In \(M\otimes B_n\) the number of lifts of this same line is
\(\boxed{Q^{n-1}N_n}\). In either lattice existence at a single \(n>e\)
is equivalent to an embedding \(E\hookrightarrow L\).
\end{theorem}
\begin{proof}
Use the regular module from Section~3 with basis \(1,x,y,xy\) from
Theorem~\ref{th:order}. Both \(x,y\) and the nine Hecke operators generate
the same \(B_n\)-algebra. For a common eigenvector \((a,b,c,d)\) with
\(x,y\)-eigenvalues \(\alpha,\beta\), multiplication gives
\(c=\alpha d,\ b=\beta d,\ a=\alpha\beta d\). Primitivity forces \(d\)
to be a unit. Normalizing \(d=1\) leaves exactly the vectors
\[
       (\alpha\beta,\beta,\alpha,1),\qquad \alpha^2=5,\quad\beta^2=10 .
\]
Each reduces to the line spanned by \(xy\), the unique residual line.
Projection by \(P\) and the local idempotent preserves the nonzero
reduction of any ambient lift. Inclusion gives the converse for existence.

For \(n\le e\), each square equation asks for a root of zero in \(B_n\).
Each root belongs to the ideal generated by
\(\pi^{\lceil n/2\rceil}\), giving \(Q^{\lfloor n/2\rfloor}\) choices each.
For \(n>e\), valuation forces \(e=2s\) and both roots to have valuation \(s\).
Write \(\alpha=\pi^s x_0\). Then \(x_0^2=u_0\bmod\pi^{n-2s}\). A square residue
gives two simple roots at this precision, and each has \(Q^s\) representatives
modulo \(\pi^{n-s}\). The same calculation with \(2u_0\) gives the second
factor. Hensel lifting of the unit roots to \(\OO_L\) gives square roots of
5 and 10 in \(L\), exactly the generators of \(E\). Section~\ref{sec:ambient}
proves the ambient factor using the residual ranks in Section~\ref{sec:rank}.
\end{proof}

\paragraph{The first step beyond \(e\) on the localized summand.}
Suppose \(e=2s\) and both unit residues are squares. At precision \(e\),
\(\alpha/\pi^s,\beta/\pi^s\) range freely modulo \(\pi^s\). For extension
to \(e+1\), their residues must square to \(\bar u_0,2\bar u_0\).
Exactly \(4Q^{e-2}\) of the \(Q^e\) lines qualify. Each has \(Q^2\)
lifts, since the next digit of either root is free. For \(L=E\) and
\(\pi=\rho\), four of 625 lines at precision two give all 2,500 lines at
precision three. The independent nine-operator digit calculation in the
companion gives the same four pairs. Only four compatible systems extend through every precision.
Beyond precision \(e\), existence requires even \(e\) and even residue
degree: the first follows from valuation and the second because the ratio
of the two square residues is \(2\). The two unit tests in the theorem
give the full criterion.

\newpage
\section{The fiber above a localized lift}\label{sec:ambient}
Fix a normalized lift \(w\) in \(H_{\m}\otimes B_n\) of the line
\(\kappa F\). Its unit coordinate determines the eigenvalue of each
operator uniquely. We compute the fiber over the line of \(w\) under
projection from the full lattice \(M\).

At \(p=887\) the edge specified by an isotropic line has a hyperspecial
vertex at one end. Keep the opposite vertex fixed and sum over the
\(p\) other edges at that vertex \cite[Theorem~1.1]{CS}. To define the
sign, represent the starting direction by \(v\) in the reduction of the
self-dual lattice \(\Lambda\). For a neighboring lattice \(\Lambda'\),
write \(pz\equiv v\ell(z)\bmod p\Lambda\) for \(z\in\Lambda'\).
The reverse direction is represented by \(v'\) with
\(h(v',z)=\ell(z)\) in the reduction of \(\Lambda'\). Scaling \(v\) by
\(a\) scales \(v'\) by \(\bar a^{-1}\), with the same sign character.
Let \(U\) denote this signed sum. If \(g\) is a local isometry, applying
\(g\) to \(pz\equiv v\ell_v(z)\) gives \(\ell_{gv}(gz)=\ell_v(z)\).
Since \(h(gv',gz)=h(v',z)\), perfection of the residual pairing on
\(g\Lambda'\) identifies the reverse vector with \(gv'\). Thus changing
the lattice frame transports the signed sum equivariantly. Two global
identifications of a neighbor with the reference lattice differ by an
element of \(\Gamma\), which acts trivially on the invariant functions.

Before taking the global quotient, choose representatives of a good
double coset at \(q\ne p\) supported at \(q\). In either composite with
\(U\), each term is indexed by one such representative and one neighboring
\(p\)-chamber. The \(q\)-choice leaves the two \(p\)-directions and
their sign unchanged. The sums therefore agree term by term, with
multiplicity over \(\Z_5\). Frame equivariance lets this identity
descend through the one-class identification in Section~2. It proves
\(T_q U=U T_q\) for each of the nine directed or inert sums at every precision.

On rows \(0,300\), respectively, \(F\) has values \(4,2\) modulo 5.
Using the least nonnegative entries of \(F\), the signed sums defining
\(UF\) are \(-34,60\). The two columns have determinant
\(3\bmod 5\). In particular \(UF\) is independent of \(F\).
If \(UF\) lay in \(PM\bmod 5\), the nine equations there would put it
on \(kF\) by Section~2. Hence \(C_0=(1-P)U\) satisfies \(C_0F\ne0\bmod 5\).

For each normalized small lift \(w\) and each \(b\in\pi B_n\), the vector
\(w+bC_0w\) has the same eigenvalues and reduction as \(w\). Its projection
under \(P\) is \(w\). Thus the projected line recovers the normalized
\(w\), and \(C_0w\) has a unit coordinate because its reduction is nonzero.
Different values of \(b\) give distinct lines, hence at least \(Q^{n-1}\)
in this fiber.

Every ambient lift projects to a primitive localized line. Its components
in the other local factors of \(PM\) vanish, since a first nonzero digit
there would be a residual eigenvector of the same character. Normalize
using the projection so that the generator is \(w+z\), with
\(z\in\pi((1-P)M\otimes B_n)\). The eigenvalues are now fixed by \(w\).
Given \(z\bmod\pi^j\), the difference of any two continuations to
\(\pi^{j+1}\) is \(\pi^j v\), where \(v\) satisfies all nine residual
equations in the complement. Section~\ref{sec:rank} proves that this
space is one-dimensional, also over \(\kappa\). Each of the \(n-1\)
successive digits therefore has at most \(Q\) choices. The constructed
lines attain this upper bound. In particular \(L=E\) gives exactly
\(25^2\cdot2{,}500=1{,}562{,}500\) ambient lines above \(\kappa F\) at
precision three.

\section{The residual eigenspace on the opposite panels}
Write \(V\subset M/5M\) for the simultaneous eigenspace with the nine
eigenvalues of \(F\). The correspondence \(U\) of Section~6 gives a second
projector \(D=(I+U)/(p+1)\). Its image distinguishes the complementary
direction from the line in \(PM\).

To identify \(D\), choose a local Witt frame with \(h(e_1,e_3)=1\)
and \(e_2\) orthogonal of norm one. Represent the opposite vertex by
\(J_0=\langle pe_1,e_2,e_3\rangle\), so
\(J_0^\#=\langle e_1,e_2,p^{-1}e_3\rangle\).
The quotient \(J_0^\#/J_0\) is a split Hermitian plane for
\(H=ph\bmod p\). The self-dual intermediate lattices \(\Lambda_i\)
correspond to the isotropic lines \(\langle u_i\rangle\), since duality
on the lattices induces orthogonality in this plane.

Choose \(a_i\) with \(H(u_i,a_i)=1\). The vector
\(v_i=pa_i\bmod p\Lambda_i\) represents the chamber direction independently
of the lift of \(a_i\) or the addition of a multiple of \(u_i\).
For \(z\bmod J_0=\lambda u_j\), its coefficient on \(a_i\) modulo
\(\langle u_i\rangle\) is \(\lambda H(u_i,u_j)\), whereas
\(h(v_j,z)=\lambda\bmod p\). Thus the reverse-vector rule of Section~6
gives sign \(\eta(H(u_i,u_j))\). In hyperbolic coordinates take
\((1,0)\) and \((s,1)\), where \(s+\bar s=0\). Distinct directions pair
to 1 or to a nonzero trace-zero element \(z\). For the latter,
\(z^{p-1}=-1\) and \(z^{(p^2-1)/2}=(-1)^{(p+1)/2}=1\).
In these directions \(I+U\) is the all-ones matrix on the \(p+1\)
neighbors. Other choices conjugate it by a diagonal sign matrix. Hence
\(U^2=(p-1)U+pI\), and \(D\) projects onto signed functions constant
on each opposite panel.

An exhaustive enumeration partitions the \(3{,}230{,}988\) chamber
coordinates into \(3{,}800\) opposite-panel classes. Each class supports
one signed constant. On these \(3{,}800\) coordinates the successive
common kernel dimensions over \(\F_5\) are
\[
\begin{array}{c|rrrrrrrrr}
  T&2&7A&7B&13A&13B&19A&19B&31A&31B\\ \hline
  \dim&4&2&2&1&1&1&1&1&1 .
\end{array}
\]
Here each operator is shifted by its target eigenvalue before taking
the kernel. A second choice of chamber in every class gives identical
matrices. In \(T_2-3I\), deleting rows and columns \(1,2,3,4\)
(numbered from zero) gives a minor of determinant \(3\bmod 5\).
The surviving line is \(kDF\), as checked on all panel classes.

It remains to compare the two projections. Applying two full rows of
the Hermitian projector \(P\) to \(UF\) gives zero at coordinates
\(0,300\). Since \(PUF\in PV=kF\) and \(F(0)=4\), the first coordinate
already proves \(PUF=0\). Now \(PF=F\) and \(DUF=pDF\). Consequently
\((P,D)\) maps \(F,UF\) to \((F,DF),(0,pDF)\), a basis of
\(kF\oplus kDF\). Taking its kernel gives
\[
 V=\langle F,UF\rangle\oplus V_0,\qquad
 V_0=V\cap\ker P\cap\ker D,\qquad d=1+\dim_k V_0 .
\]
Here \(d=\dim_k(V\cap\ker P)\). We now determine \(V\) on the full
chamber space and hence compute \(V_0\).

\section{Two rank certificates on the full chamber space}\label{sec:rank}
Let \(T\) stack the nine operators shifted by their scalars in Section~2,
so \(V=\ker T\). Signed conjugation \(c\) fixes the inert operator and
exchanges \(S_A=T_{q,A}-t_q I\) with \(S_B=T_{q,B}-t_q I\) at each
split prime. Thus \(V\) splits into even and odd parts over \(k\).
For input \(cx=\epsilon x\), twice the output projection of sign
\(\delta\) is
\[
 (1+\delta c)S_Ax=(S_A+\delta\epsilon S_B)x .
\]
Both output signs are retained at each of \(7,13,19,31\). Together they
recover both directed equations since \(2\) is a unit.

There are \(1{,}615{,}346\) conjugate pairs and \(222\) positive and
\(74\) negative fixed chambers. The even and odd dimensions are thus
\(1{,}615{,}568\) and \(1{,}615{,}420\). Direct evaluation on every
chamber verifies \(TF=T(UF)=0\) and that both vectors are odd. With
columns \(F,UF\), evaluation on chambers \(0,300\) gives
\(\left(\begin{smallmatrix}4&1\\2&0\end{smallmatrix}\right)\), of
determinant \(3\) in \(k\). Setting these two evaluations to zero selects
a unique representative of each odd vector modulo \(\langle F,UF\rangle\).

For each input space below, form a square matrix \(A_0\) and a
32-row matrix \(L_0\) from linear combinations of rows of the restricted
\(T\). The square combines inert equations with split projections.
\(L_0\) takes four equations of each output sign per split prime.
For a fixed 32-column matrix \(B\), the block Hankel matrix with blocks
\(L_0 A_0^{i+j}B\) factors as the stack of \(L_0 A_0^i\) times the block
columns \(A_0^jB\). The first factor has row space contained in that of
the restricted \(T\), including at \(i=0\). Hence its product gives a
rank lower bound for \(T\) for this particular choice of \(B\).

\begin{center}\small
\begin{tabular}{lrrrr}
\toprule
Input & Dimension & Hankel rows & Left nullity & Rank\\ \midrule
Even &1,615,568&1,615,584&16&1,615,568\\
Odd, zero at \(0,300\)&1,615,418&1,615,424&6&1,615,418\\
\bottomrule
\end{tabular}
\end{center}
\paragraph{Why the certificate gives the exact left nullity.}
Write \(m,k'\) for the numbers of block rows and columns,
\(d=m+k'-1\) and \(S_j=L_0A_0^jB\). Set
\[
 G(X)=\sum_{j=0}^{d-1}S_jX^j,\qquad F_*=\binom{G}{-I_{32}},
 \qquad s=(0^{32},1^{32}).
\]
For a block row \(v=(v_0,\ldots,v_{m-1})\), put
\(p(X)=\sum_i v_iX^{m-1-i}\). The coefficients of \(pG\) in degrees
\(m-1,\ldots,d-1\) are precisely the blocks of \(vH\), where \(H\)
is the Hankel matrix. Thus \(vH=0\) exactly when
\((p,q)F_*=0\bmod X^d\) with \(\deg p<m,\ \deg q<m-1\).
Here \(q\) is uniquely the part of \(pG\) below degree \(m-1\).
Together the bounds say that the maximum of coordinate degree plus
shift \(s_i\) is less than \(m\).

The point is to certify \emph{all} relations. At order \(a\), let \(F\)
be the current input with \(F(0)\) of column rank 32. The map
\(u\mapsto uF\bmod X^a\) is onto by successive coefficient solves,
so its kernel has codimension \(32a\) over the ground field.
For a proposed square factor \(Q\) the verifier checks
\(QF=0\bmod X^a\), invertibility of its shifted leading matrix,
and \(\sum_i\delta_i-\sum_i s_i=32a\), for shifted row degrees
\(\delta_i\). The leading matrix consists of the coefficients of
\(X^{\delta_i-s_j}\) in entries \(Q_{ij}\) (zero at negative exponents).
Its invertibility makes the displayed difference \(\deg\det Q\).
By Smith normal form this is the codimension of the row span;
inclusion and equal codimension prove spanning.

Apply the test first at \(a=\lfloor d/2\rfloor\), then at \(d-a\) to
\((QF_*/X^a)\bmod X^{d-a}\), checking its constant rank and using the
first factor's row degrees as shifts. Every full relation factors
through \(Q\). Invertible leading matrices prevent cancellation at the
largest shifted degree, so for the final degrees \(\delta_i\) the
left nullity is \(\sum_i\max(0,m-\delta_i)\).
The even and odd archives explain the factor tests and list the degrees in
\texttt{BLOCK\_HANKEL\_METHOD.md} and \texttt{METHOD.md}, respectively.

Both ranks attain the input dimension. Restoring the two odd directions
gives \(V=kF\oplus kUF\), hence full-stack rank \(3{,}230{,}986\).
Since \(PV=kF\), the kernel of \(P|_V\) has dimension one.
Scalar extension preserves the kernel. This is the dimension needed
in Section~6 for the ambient upper bound. For the translation we also
use the separate calculation \(PUF=0\) of Section~7. It identifies
\(V\cap\ker P=kUF\); the injectivity of \((P,D)\) on the plane then
gives \(V_0=0\).

\newpage
\section{The translation on the ambient block}\label{sec:translation}
Put \(T=-J/p\), so \(P=(1+T)/(p+1)\), and take the translation in the
order \(W=p^{-1}TU\). Localize \(M\) at the residual character of the
algebra generated by the nine good operators. Denote the resulting
summand by \(M_{\m}\). Both \(P\) and \(D=(1+U)/(p+1)\) preserve this
summand because each commutes with the good operators. An eigenline
over \(B_n\) above the specified residual character lies in this factor:
a first nonzero digit of its projection to any other factor would give
a residual eigenvector there with that same character.

On \(H_{\m}=PM_{\m}\simeq A\), the endomorphism \(PUP\) is multiplication
by an element \(a\in A\). Put \(C=(1-P)UP\) and \(B=PU(1-P)\). The
idempotence of \(D\) gives \(U^2=(p-1)U+p\), hence
\[
 BC=p+(p-1)a-a^2=(p-a)(a+1)=b\qquad\text{on } H_{\m}.
\]
Since \(aF=PUF=0\) in the residue space, \(a\) has residue zero and
\(b\) is a unit. The left inverse \(b^{-1}B\) therefore splits a second
copy \(CH_{\m}\) off \((1-P)M_{\m}\). Any remaining summand is free over
\(\Z_5\). If nonzero, its reduction has a common eigenvector: take the
last nonzero power of the residual maximal ideal acting on that reduction.
Section~\ref{sec:rank} exhausts the eigenspace with \(F\) and \(CF=UF\)
in the two known summands. This proves \(M_{\m}=H_{\m}\oplus CH_{\m}\).

In the coordinates \((h,h')\mapsto h+Ch'\), the action is
\[
 T=\begin{pmatrix}p&0\\0&-1\end{pmatrix},\quad
 U=\begin{pmatrix}a&b\\1&p-1-a\end{pmatrix},\quad
 W=\begin{pmatrix}a&b\\-1/p&(a+1-p)/p\end{pmatrix}.
\]
The second column of \(U\) follows by applying its quadratic relation to
\(H_{\m}\). Thus \(\det W=1\) and \(Z=\operatorname{tr}W=((p+1)a-(p-1))/p\).
On the residual plane with basis \(F,UF\), \(W\) has matrix
\(\left(\begin{smallmatrix}0&2\\2&2\end{smallmatrix}\right)\).
The kernel of \(W-I\) is its unique stable line
\(\ell_W=k(F+3UF)\). In this basis the commutator \(PD-DP\) is
\(\left(\begin{smallmatrix}0&4\\3&0\end{smallmatrix}\right)\).

For a local coefficient ring and a character \(\chi\) of \(A\), Section~5
gives the eigenmodule in each regular copy: a single vector with last
coordinate 1 generates all solutions. A primitive ambient eigenline for
\(\chi\) is therefore a pair of multiples of this vector up to common unit
scaling, with at least one coefficient a unit. Imposing \(W\) forces the
second coefficient to be a unit by the lower-left entry \(-1/p\).
Normalize the pair to \((h,1)\). For translation eigenvalue \(s\), the
second row gives \(h=\chi(a)+1-p-ps\), and the first row then gives
\(s^2-\chi(Z)s+1=0\). Conversely every root gives exactly one such line.

\newpage
\section{Measuring the discriminant}\label{sec:measure}
The adjoint from Section~3 fixes \(P\) and \(U\). For \(U\), write \(m_i\)
for the orbit size of chamber \(i\) and \(n_i\) for its multiplicity
in its signed panel of 888 directions. The enumeration verifies
\(n_i\sum_{j\text{ in the panel}}m_j=888m_i\) in each panel. The signed
average \(D\) is therefore self-adjoint for the orbit-weight pairing,
as is \(U=888D-I\). The projector onto \(H_{\m}\) is self-adjoint:
the paired directions have equal residual targets, so the adjoint fixes
the factor idempotent, as well as \(P\). Its image is orthogonal to its
kernel, hence the rational pairing on the image is nondegenerate.
Thus the self-adjoint compression \(PUP\) represents a fixed element
of \(A\). Since the adjoint negates \(R,S\) and fixes \(RS\),
\(a\) belongs to \(O+O\,RS\).

Let \(w\) be the normalized good eigenvector on the embedding of
Section~4 with \(x=\rho,\ y=\rho t\). Measure \(a\) from
\(aw=888P(Dw)-w\) modulo \(125\mathcal O_E\). The signed averages of
\(w\) at chambers 0 and 300 fix the values of \(Dw\) there. The latter
is a unit at 300. We solve for \(Dw\) on 3,800 panels using their
integer good-operator matrices. The residual system uses all inert
rows except \(1,2,3,4\), rows \(1,2\) at \(7A\), row \(1\) at \(13A\),
and the normalization at 300 (row indices start at zero). Its determinant
is 1 modulo 5. This gives uniqueness of each digit correction, and
substitution verifies all nine equations on every panel. Two constructions
of the rows of \(P\), by direct summation and by weighted adjunction,
agree on all 7,600 integer numerators.

\begin{center}\small
\begin{tabular}{rccc}
\toprule
Chamber & \(w\) & \(Dw\) & \(P(Dw)\)\\ \midrule
0   & \((49,80,117,31)\)&\((0,0,0,0)\)&\((33,65,29,42)\)\\
300 & \((42,35,77,27)\)&\((4,50,88,48)\)&\((114,110,114,49)\)\\
\bottomrule
\end{tabular}
\end{center}
Coordinates use \(1,t,\rho,t\rho\) modulo 125. Both divisions by \(w\)
give \(a=95+85t\) at this precision. The good eigenvalues give
\(RS=100+30t\) there. For \(a=c+dRS\), the \(t\)-coordinate gives
\(6d=17\bmod25\), hence \(d=7\bmod25\), and the constant gives
\(c=20\bmod125\). The factor of 5 in the \(t\)-coordinate is why
recovering \(a\bmod25A\) uses an extra digit in the normalization.
Consequently
\[
 a\equiv20+7RS,\quad Z\equiv2+18RS,\quad
 \Delta=Z^2-4\equiv22RS\pmod{25A}.
\]
The last calculation uses \(R^2,S^2\in5A\).

For the refined order it suffices to know \(a=20+10t\bmod25\OO_E\).
A second calculation solved four successive \(\rho\)-digits from the
integer matrices, the good eigenvalues and the normalization at chamber
300. Before comparison with the stored panel vector, the reconstructed
vector satisfied all nine equations on all 3,800 panels. The two unit
anchors gave \(20+10t\bmod25\). The solves share the rows and branch
input. Replacing \(t\) by \(-t\) gave the forced conjugate \(20-10t\),
an implementation check by equivariance of the integer matrices. Substitution gives \(Z=2+15t\) and
\(\Delta=10t\bmod25\OO_E\).
The adjoint extends to the normalization \(C=\OO_E\) of Section~4, fixes \(T=RS/5\) and \(u=R^2/5\), and
acts trivially on \(C/RC=\F_5(\bar T)\). By uniqueness of the two
Hensel lifts in Section~4 it fixes \(b,t\); hence it negates
\(x=R/b\) and \(y=xt\). Its fixed field in \(E\) is exactly \(\Q_5(t)\).
In the measured embedding the leading digits \(R/\rho=1,\ S/\rho=t\)
in the residue field fix the signs of \(x\) and \(t\). Thus
\(\Delta=10t+25h\) with \(h\in\Z_5[t]\). Since \(xy=5t\), the unit \(\Delta/(2xy)\) belongs
to \(1+5\Z_5[t]\) and has a square root \(\epsilon\) in this group. The
inclusion \(5\Z_5[t]\subset A\) puts \(\epsilon\) and its inverse in the
integral order. This step turns the finite measurement into an exact
change of generator.

\newpage
\section{Counting translation eigenlines}\label{sec:refined}
Over a local Artin \(O\)-algebra, call a primitive line \emph{refined}
if it is stable under the nine good operators and the translation \(W\).
\begin{theorem}\label{th:refined}
Use the regular block of Theorem~\ref{th:order}, the integral panel
relations and residual kernel of Sections~6--8, and the adjoint and
measured scalar of Sections~9--10. Then the algebra
parametrizing the primitive good eigenlines stable under \(W\) in this
block is
\[
 \mathcal B=A[s]/(s^2-Zs+1)
 \simeq\Z_5[x,y,r]/(x^2-5,\ y^2-10,\ r^2-2xy).
\]
Let \(K=E(v)\), \(v^2=2t\). All refined lines reduce to
\(\kappa(F+3UF)\). In the notation of Theorem~\ref{th:lift}, their
number at precision \(n\) is
\[
 \begin{cases}
 Q^{3\lfloor n/2\rfloor},&n\le e,\\
 8Q^{3e/2},&n>e\ \text{and }K\hookrightarrow L,\\
 0,&n>e\ \text{and }K\not\hookrightarrow L.
 \end{cases}
\]
\end{theorem}
\begin{proof}
The unit chart in Section~\ref{sec:translation} identifies a refined
line with a character of \(A[s]/(s^2-Zs+1)\). Substituting
\(r=(2s-Z)/\epsilon\) gives \(r^2=2xy\), with inverse \(s=(Z+\epsilon r)/2\).
The norm of \(2t\) from \(\F_{25}\) to \(\F_5\) is \(-8=2\bmod5\),
a nonsquare. Thus \(K/E\) is unramified quadratic. The generic fiber
is \(K\) via \(r=\rho v\). In the normalization basis
\(1,t,v,tv,\rho,\rho t,\rho v,\rho tv\), the order is spanned by
\(1,\rho,\rho t,5t,\rho v,5v,5tv,5\rho tv\). Its index is \(5^4\).
Its conductor is \(5\OO_K\), since it contains this ideal and omits
\(\rho tv\) from the next larger ideal \(\rho\OO_K\).

Count triples \((\alpha,\beta,\gamma)\) with squares \(5,10,2\alpha\beta\).
For \(n\le e\), \(\alpha,\beta\) belong to \(\pi^{\lceil n/2\rceil}B_n\).
Their product is zero and \(\gamma\) ranges over the same ideal. For
\(n>e\), Theorem~\ref{th:lift} forces \(e=2h\) and \(E\hookrightarrow L\)
if any good lift exists. Each of the first two roots has the form
of a signed exact root plus a multiple of \(\pi^{n-h}\). The exact roots
have valuation \(h\), so their product modulo \(\pi^n\) is independent
of both free corrections. For the chosen pair of embeddings it is
\(\pm5t\). Thus the third equation requires a square root of the
leading unit of \(\pm10t\). Since \(5\) and \(-1\) are squares in \(L\)
in this case, this holds precisely when \(2t\) is a square in \(L\),
equivalently \(K\hookrightarrow L\). Each root equation then gives
\(2Q^h\) choices, by the unit-root calculation of Section~5.
\end{proof}

Over \(E\) the 15,625 refined lines at precision two have no continuation
to precision three. At precision three Theorem~\ref{th:lift} still gives
1,562,500 good eigenlines above \(\kappa F\). Over \(K\) each of the four
characteristic-zero good embeddings admits two translation roots. Their
difference has valuation one, so the two become distinct modulo \(\rho^2\).

\newpage
\section{Which finite lines continue?}\label{sec:reduction}
Write \(\mathcal R_n(L)\) for the set counted in Theorem~\ref{th:refined}.
Reduction of coefficients sends \(\mathcal R_m(L)\) to \(\mathcal R_n(L)\)
for \(m>n\ge1\). The coordinates \((\alpha,\beta,\gamma)\) in the proof
commute with reduction. In particular, two triples define the same
reduced line exactly when their three coordinates agree at that precision.

\begin{theorem}\label{th:reduction}
Let \(I_{m,n}\) be the number of lines at precision \(n\) that extend
to precision \(m\). For \(m\le e\),
\[
 I_{m,n}=Q^{3\max(n-\lceil m/2\rceil,0)}.
\]
For \(m>e\), the image is empty unless \(K\hookrightarrow L\).
When this embedding exists, put \(h=e/2\). Then
\[
 I_{m,n}=
 \begin{cases}
  1,& n\le h,\\
  8Q^{3\max(n-m+h,0)},& n>h .
 \end{cases}
\]
Every line in a nonempty image has exactly
\(\lvert\mathcal R_m(L)\rvert/I_{m,n}\) continuations to precision \(m\).
\end{theorem}
\begin{proof}
For \(m\le e\) the triples form the cube of the ideal
\(\pi^{\lceil m/2\rceil} B_m\). Its reduction to \(B_n\) is the cube
of the image ideal, which gives the stated size and equal fibers.

Suppose \(m>e\) and \(K\hookrightarrow L\). There are eight exact
triples in \(\OO_L\). For each, the three coordinates have valuation
\(h\). The square-root calculation in Section~11 gives the solutions
at precision \(m\) as the union of the translates of
\((\pi^{m-h}B_m)^3\) by these triples. In particular the free digits
of the first two coordinates have zero effect on the right-hand side
of the third equation at precision \(m\).

Two distinct exact triples differ at valuation \(h\) in at least one
coordinate. Indeed, either a sign in one of the first two coordinates
changes, or just the sign of the third changes. Since \(m-h>h\), the
eight translates are disjoint. If \(n\le h\) they all reduce to the
zero triple. If \(n>h\) their images remain disjoint, and each has
\(Q^{3\max(n-m+h,0)}\) elements. Reduction of the cube ideal has the
same kernel in every translate, proving the fiber assertion.
\end{proof}

Suppose \(K\hookrightarrow L\) and \(n>h=e/2\). At every
\(m\ge n+h\) the image consists of the reductions of the eight exact
triples. These are precisely the lines at \(n\) with a compatible
infinite lift. For \(n\ge e\), taking one further step gives
\(8Q^{3(h-1)}\) survivors.

For \(L=K\), \(e=2\) and \(Q=625\). Of the \(244{,}140{,}625\) refined
lines at precision two, exactly eight extend to precision three. Each
has \(625^3=244{,}140{,}625\) continuations. At every precision
\(n\ge3\) the total is \(1{,}953{,}125{,}000\), yet only eight extend
even one digit further. For example
\((\rho+\rho^2,\rho t,\rho v)\) solves the three equations modulo
\(\rho^3\). Its first square differs from 5 by \(2\rho^3\bmod\rho^4\),
an error that changing the next digit cannot remove.

\newpage
\section{Scope, further extensions, and assurance}
The counts and reduction maps persist upon adjoining any integral good
operator \(V\) commuting with the nine operators and with \(P,U\), when
its eigenvalue is free. Indeed, \(V\) preserves the local factor and
acts on \(H_{\m}\simeq A\) by multiplication by some \(d\in A\).
It commutes with \(C=(1-P)UP\), so it acts by the same \(d\) on the
second copy \(CH_{\m}\) in Section~\ref{sec:translation}. Every counted
line of good character \(\chi\) thus has \(V\)-eigenvalue \(\chi(d)\)
at its given precision. Prescribing an arithmetic target for that value
requires a separate comparison.

As a numerical check on the integral model, all nine eigenvalues and a
normalized vector on 3,505 basis columns were computed modulo \(5^{512}\)
for the embedding used in Section~4. At each stage the lifted vector
equations determine the previous digit. The final free digit is discarded.
On twelve further rows the unshifted integer evaluation matrices give
\(12\cdot9\cdot4=432\) scalar comparisons in the basis \(1,t,\rho,t\rho\).
All agree at the stated modulus. This checks the chosen branch at finite
precision. Characteristic-zero existence follows from Theorem~\ref{th:order}.

This paper uses the author's own published \emph{AI Assisted Mathematical
Research Public Release Standard} (AIM-R), version 2.6, editorial edition
2 \cite{AIMR}. A fresh GPT review assessed readability using the six questions in the companion guide \cite{Readability}. The order identification is a candidate computational result;
Theorems~\ref{th:lift}--\ref{th:reduction} depend on it. The evidence consists of exact
finite-field ranks and matrix identities, integral arguments, and independent
row equations evaluated with integer arithmetic. A second implementation
enumerated norm frames and evaluated the Hermitian character on transformed
vectors. All \(24{,}850{,}450\) entries modulo 25 agreed across the projector
minor, the shifted inert array and ten rows per split direction. With the
same orbit labels, row and column choices, and elimination code, these data
gave the same block and cyclic determinant. Claude examined all four proofs using the reading copy. GPT also replayed the polynomial witnesses against the stored moments.

Claude, GPT and Codex assisted with the mathematics, computation and
drafting. Robert Barritz directed the research and takes responsibility
for the paper.

The companion archive \texttt{level887-support-v1.zip} contains the data,
code and verification report (\texttt{VERIFICATION.md}).
Original material is designated CC0 1.0; cited and third-party material
retains its applicable rights. Corrections identifying the edition and
affected statement may be sent via \url{https://tally.so/r/XxVr7O}.

\end{document}